\documentclass[aps,pra,reprint,superscriptaddress,amsfonts,amssymb,amsmath]{revtex4-2}

\usepackage{newtxtext}
\usepackage{amsthm}
\usepackage{newtxmath}
\usepackage{pgfplots}
\usetikzlibrary{arrows.meta}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Exponential violation of multiplicativity for fermionic Gaussian extent},
  pdfauthor={Masahiro Hoshino}
}

\definecolor{many}{HTML}{257DE0}
\definecolor{few}{HTML}{F47230}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\MNO}{M_{\mathrm{NO}}^{[\alpha]}}
\newcommand{\MOG}{M_{\mathrm{OG}}^{[\alpha]}}

\begin{document}

\title{Exponential violation of multiplicativity for fermionic Gaussian extent}
\author{Masahiro Hoshino}
\email{hoshino-masahiro921@g.ecc.u-tokyo.ac.jp}
\affiliation{Department of Physics, The University of Tokyo, 7-3-1 Hongo, Bunkyo-ku, Tokyo 113-0033, Japan}

\begin{abstract}
  The fermionic Gaussian extent controls the cost of classically simulating a non-Gaussian fermionic computation by decomposing its input states into superpositions of Gaussian states.
  Whether the extent is multiplicative under tensor products, so that decomposing each input separately is optimal, has been an open problem.
  We show that the extent is not multiplicative by constructing states for which decomposing two copies jointly is cheaper than decomposing them separately by a factor exponential in the number of modes.
  For any fixed number of copies, it suffices to decompose them in pairs, and a joint decomposition of all the copies gives no further exponential reduction in the cost.
  We also show that the Gaussian fidelity of these states, i.e., their largest squared overlap with a Gaussian state, violates multiplicativity exponentially.
  Whether natural-orbital participation entropies can be strictly subadditive has been another open problem, and we show that they are for the states we construct.
  Finally, we show that the states can be chosen so that they can be prepared by quantum circuits of polynomial size, and we modify the construction to obtain the same violation at half filling.
\end{abstract}

\maketitle

\section{Introduction}

Fermionic Gaussian states describe noninteracting fermions, and their evolution under Gaussian operations can be simulated efficiently on a classical computer.
Quantum computations with non-Gaussian inputs can also be simulated by decomposing each input into a superposition of Gaussian states and processing each term separately~\cite{DiasKoenig2024,ReardonSmithOszmaniecKorzekwa2024,CudbyStrelchuk2023}.
The cost of these methods is controlled by the fermionic Gaussian extent, which is the square of the smallest possible sum of the absolute values of the coefficients in such a decomposition.

When a quantum computation consumes several non-Gaussian states, the cost of simulating it classically depends on whether the Gaussian extent is multiplicative under tensor products.
If it is, decomposing each input separately is already optimal.
If it is not, a joint decomposition into Gaussian states that are entangled across the inputs can reduce the cost.

Whether the fermionic Gaussian extent is multiplicative in general has been an open problem.
Multiplicativity has been proven only in special cases, first for two even four-mode states~\cite{DiasKoenig2024} and later whenever one of the two states is a four-mode parity eigenstate~\cite{ReardonSmith2024}.
By contrast, the analogous property fails for the stabilizer extent~\cite{Heimendahl2021} and for the extent defined by bosonic Gaussian states~\cite{Hahn2025}.
For fermions, Ref.~\cite[Sec.~5.4]{CudbyStrelchuk2023} discusses how one might find a counterexample, and Ref.~\cite[Appendix B.2]{SierantStornatiTurkeshi2026} notes that the multiplicativity of both the extent and the Gaussian fidelity, i.e., the largest squared overlap with a Gaussian state, remains unclear in general.

A related open problem concerns the natural-orbital participation entropies, which quantify how widely a state spreads over a Gaussian basis that puts its covariance matrix into normal form.
These entropies are subadditive under tensor products, and Ref.~\cite[Appendix C.1]{Tarabunga2026} raises the question of whether the inequality can be strict when the covariance matrices of the two states share an eigenvalue.

Here, we resolve both problems with a single construction.
We show that the extent is not multiplicative and that the violation can be exponential even for two copies of a single state.
For every sufficiently large $N$, we construct a state $\Psi$ on $N$ modes with
\begin{equation}
  \frac{\xi_G(\Psi^{\otimes2})}{\xi_G(\Psi)^2}=2^{-N/5+O(\log N)},
  \label{eq:intro}
\end{equation}
where $\xi_G(\psi)$ is the Gaussian extent of a state $\psi$, i.e., the smallest value of $(\sum_j|c_j|)^2$ over all decompositions $\ket{\psi}=\sum_jc_j\ket{g_j}$ into Gaussian states $\ket{g_j}$.
Thus, decomposing two copies of $\Psi$ jointly is exponentially cheaper than decomposing them separately.
For any fixed number of copies, decomposing them in pairs is optimal up to a polynomial factor, so entangling more than two copies gives no further exponential gain.

We prove analogous results for the Gaussian fidelity and the participation entropies of $\Psi$.
The fidelity violates multiplicativity by a factor of $2^{N-O(\log N)}$, which is close to the upper bound of $2^{N-1}$ that we derive for states of even parity.
The natural-orbital participation entropies are strictly subadditive for two copies of $\Psi$ at every R\'enyi order.
Since the two copies have the same covariance matrix and therefore share all its eigenvalues, this resolves the second problem.

The violation arises because constraints from commuting Pauli operators greatly reduce the cost of decomposing two copies jointly but hardly affect the cost of decomposing one copy.
We take $\Psi$ to be a random superposition of states in a common eigenspace of these operators.
For a suitable choice of the operators, the squared overlap of $\Psi$ with every Gaussian state is at most $2^{-N}$ up to a polynomial factor, and the extent of one copy is therefore nearly maximal.
For two copies, we use a Gaussian basis in which the expansion coefficients are proportional to Pauli expectation values of $\Psi$.
All but an exponentially small fraction of these coefficients vanish because $\Psi$ lies in the eigenspace, which makes the joint decomposition exponentially cheaper.

The rest of this paper is organized as follows.
In Sec.~\ref{sec:results}, we define the Gaussian fidelity and extent and state the main theorems.
In Sec.~\ref{sec:construction}, we construct the states and prove the exponential violation for two copies.
We then determine the extent and the fidelity of any fixed number of copies up to polynomial factors in Sec.~\ref{sec:powers}.
In Sec.~\ref{sec:entropies}, we use these estimates to prove that the participation entropies are strictly subadditive and to show that, for two or more copies, their dependence on the R\'enyi order changes at order two.
In Sec.~\ref{sec:extensions}, we show that the states can be chosen so that they can be prepared by quantum circuits of polynomial size, and we modify the construction to obtain the same violation at half filling.
We discuss implications and open questions in Sec.~\ref{sec:discussion}.

\section{Gaussian extent and the violation of multiplicativity}
\label{sec:results}

In this section, we define the Gaussian fidelity and the Gaussian extent and state our two main results on their multiplicativity.
The first is the exponential violation for two copies of a single state (Theorem~\ref{thm:violation}), and the second is an estimate of both quantities for any fixed number of copies of this state (Theorem~\ref{thm:powers}).

\subsection{Gaussian fidelity and extent}

Let $\mathcal G_N$ be the set of pure fermionic Gaussian states on $N$ modes, of either parity, regarded as unit vectors with arbitrary phases.
We work in the occupation basis, and in a tensor product we place the modes of each state before those of the next.
We call a state even if it is a superposition of occupation vectors with even particle numbers.
We write $\psi$ and $\phi$ for general states, $\Psi$ for the states constructed in Sec.~\ref{sec:construction}, and $\Phi$ for the states at half filling obtained from them in Sec.~\ref{sec:half}.
For a normalized state $\psi$, the Gaussian fidelity and the Gaussian extent are defined as
\begin{align}
  F_G(\psi)   & =\max_{g\in\mathcal G_N}|\langle g|\psi\rangle|^2, \label{eq:fidelity} \\
  \xi_G(\psi) & =\inf_{\ket{\psi}=\sum_j c_j\ket{g_j},\ g_j\in\mathcal G_N}
  \left(\sum_j|c_j|\right)^2. \label{eq:extent}
\end{align}
Taking the inner product of $\psi$ with any decomposition in Eq.~\eqref{eq:extent} gives $1\le\sqrt{F_G(\psi)}\sum_j|c_j|$, and hence
\begin{equation}
  \xi_G(\psi)\ge F_G(\psi)^{-1},
  \label{eq:inverse-fidelity}
\end{equation}
which we call the inverse-fidelity bound.

The two quantities satisfy opposite inequalities under tensor products.
Since every pure Gaussian state has definite parity, tensor products of such states are again Gaussian, and we have
\begin{align}
  \xi_G(\psi\otimes\phi) & \le\xi_G(\psi)\,\xi_G(\phi), \label{eq:submultiplicative} \\
  F_G(\psi\otimes\phi)   & \ge F_G(\psi)\,F_G(\phi). \label{eq:supermultiplicative}
\end{align}
The question is whether these inequalities can be strict and, if so, how far they can be from equality.

For the fidelity, a simple argument limits the violation.
Consider a Gaussian state $g$ on the modes of $\psi\otimes\phi$.
If the modes of $\phi$ are measured in the occupation basis, the modes of $\psi$ are left in a pure Gaussian state for each outcome.
By the Cauchy-Schwarz inequality, $|\langle g|\psi\otimes\phi\rangle|^2$ is at most the average of the squared overlaps of $\psi$ with these Gaussian states, and hence at most $F_G(\psi)$.
The same argument applies with the roles of $\psi$ and $\phi$ exchanged, so we obtain
\begin{equation}
  F_G(\psi\otimes\phi)\le\min\{F_G(\psi),F_G(\phi)\}.
  \label{eq:fidelity-limit}
\end{equation}

\subsection{Exponential violation of multiplicativity}

Our first main result shows that both inequalities~\eqref{eq:submultiplicative} and~\eqref{eq:supermultiplicative} can be exponentially far from equality, even when the two states are identical.

\begin{theorem}[Exponential violation of multiplicativity]\label{thm:violation}
  For every sufficiently large $N$, there is a normalized even state $\Psi$ on $N$ modes, with real amplitudes in the occupation basis, such that
  \begin{align}
    \frac{\xi_G(\Psi^{\otimes2})}{\xi_G(\Psi)^2} & \le2^{-N/5+O(\log N)}, \label{eq:ratio-extent} \\
    \frac{F_G(\Psi^{\otimes2})}{F_G(\Psi)^2}     & \ge2^{N-O(\log N)}. \label{eq:ratio-fidelity}
  \end{align}
\end{theorem}

We prove this theorem in Sec.~\ref{sec:construction} and illustrate the mechanism of the violation in Fig.~\ref{fig:mechanism}.
When the two copies are decomposed separately, only products of Gaussian states on the individual copies are used, whereas a joint decomposition can use Gaussian states entangled across the copies.
In a suitable basis of such entangled states, $r=\lfloor N/5\rfloor$ Pauli constraints on $\Psi$ leave at most a fraction $2^{-r}$ of the coefficients of $\Psi^{\otimes2}$ nonzero.

For the fidelity, the violation in Eq.~\eqref{eq:ratio-fidelity} is the largest possible for even states up to a polynomial factor.
Every even state $\psi$ has probability at least $2^{1-N}$ on at least one of the $2^{N-1}$ even occupation vectors, so $F_G(\psi)\ge2^{1-N}$.
Equation~\eqref{eq:fidelity-limit} then gives $F_G(\psi^{\otimes2})/F_G(\psi)^2\le F_G(\psi)^{-1}\le2^{N-1}$.
Together with Theorem~\ref{thm:violation}, this implies
\begin{equation}
  \max_{\psi}\frac{F_G(\psi^{\otimes2})}{F_G(\psi)^2}=2^{N-O(\log N)},
  \label{eq:largest-fidelity}
\end{equation}
where the maximum is taken over all even states $\psi$ on $N$ modes.

\begin{figure*}[t]
  \centering
  \definecolor{mechanismtext}{HTML}{1C2733}
  \definecolor{mechanismmuted}{HTML}{485765}
  \definecolor{mechanismrule}{HTML}{BAC3CB}
  \definecolor{mechanismgray}{HTML}{F2F4F5}
  \definecolor{mechanismtint}{HTML}{ECF4FC}
  \definecolor{mechanismblue}{HTML}{184F83}
  \begin{tikzpicture}[
      x=1cm,y=1cm,font=\small,text=mechanismtext,
      mode/.style={circle,fill=mechanismtext,inner sep=0pt,minimum size=3.6pt},
      gray box/.style={draw=mechanismrule,fill=mechanismgray,rounded corners=3pt},
      flow arrow/.style={-{Stealth[length=4pt,width=4pt]},draw=mechanismmuted,line width=0.6pt},
      panel title/.style={anchor=west,font=\small\bfseries,inner sep=0pt}]
    \path[use as bounding box] (0,0) rectangle (17.0,4.74);
    \draw[mechanismrule] (4.19,1.10) to (4.19,4.64);

    \node[panel title] at (0.15,4.53) {(a) Separate decompositions};
    \foreach \modex/\copyindex in {1.30/1,2.80/2}{
        \node[font=\footnotesize] at (\modex,3.93) {Copy \copyindex};
        \draw[gray box] (\modex-0.36,2.34) rectangle (\modex+0.36,3.68);
        \foreach \modey in {3.43,3.13,2.56} \node[mode] at (\modex,\modey) {};
        \node[font=\scriptsize,inner sep=0pt] at (\modex,2.94) {$\vdots$};
      }
    \node[text=mechanismmuted] at (2.05,1.92) {Products of Gaussian states};
    \node at (2.05,1.34) {$\xi_G(\Psi)^2=2^{2N-O(\log N)}$};

    \node[panel title] at (4.50,4.53) {(b) Joint decomposition in the Gaussian Bell basis};
    \draw[gray box] (4.54,2.34) rectangle (6.82,3.68);
    \foreach \modex/\copyindex in {5.06/1,6.30/2}{
        \node[font=\footnotesize] at (\modex,3.93) {Copy \copyindex};
        \node[font=\scriptsize,inner sep=0pt] at (\modex,2.94) {$\vdots$};
      }
    \foreach \modey in {3.43,3.13,2.56}{
        \draw[mechanismtext,line width=0.8pt] (5.06,\modey) to (6.30,\modey);
        \node[mode] at (5.06,\modey) {};
        \node[mode] at (6.30,\modey) {};
      }
    \node[text=mechanismmuted] at (5.68,1.92) {Paired modes};
    \draw[flow arrow] (6.97,3.07) to (7.32,3.07);

    \node at (12.15,3.97) {$c_w=\langle B_w\mid\Psi^{\otimes2}\rangle=2^{-N/2}\langle\Psi\mid P_w^\dagger\mid\Psi\rangle$};
    \draw[gray box] (7.44,2.56) rectangle (9.70,3.58);
    \node[align=center] at (8.57,3.07) {All Bell labels\\$2^{2N}$};
    \draw[flow arrow] (9.83,3.07) to (12.45,3.07);
    \node[font=\footnotesize,anchor=south] at (11.14,3.13) {$r$ Pauli constraints};
    \node[font=\footnotesize,anchor=north,text=mechanismmuted] at (11.14,3.00) {$c_w=0$ if $w\notin L^\perp$};
    \draw[rounded corners=3pt,fill=mechanismtint,draw=mechanismblue] (12.58,2.56) rectangle (16.86,3.58);
    \node[align=center,text=mechanismblue] at (14.72,3.07) {At most $2^{2N-r}$\\nonzero coefficients};
    \draw[flow arrow] (14.72,2.45) to (14.72,1.66);
    \node[font=\footnotesize,anchor=east,text=mechanismmuted] at (14.54,2.05) {Cauchy-Schwarz};
    \node[text=mechanismblue] at (14.72,1.34) {$\xi_G(\Psi^{\otimes2})\le 2^{2N-r}$};

    \fill[mechanismtint,rounded corners=3pt] (0.14,0.15) rectangle (16.86,0.91);
    \node[anchor=west] at (0.34,0.53) {\textbf{Extent}\quad $\xi_G(\Psi^{\otimes2})/\xi_G(\Psi)^2\le 2^{-r+O(\log N)}\quad (r=\lfloor N/5\rfloor)$};
    \draw[mechanismrule] (8.65,0.27) to (8.65,0.79);
    \node[anchor=west] at (8.89,0.53) {\textbf{Fidelity}\quad $|c_0|^2=2^{-N}\ \Longrightarrow\ F_G(\Psi^{\otimes2})\ge 2^{-N}$};
  \end{tikzpicture}
  \caption{Mechanism of the violation of multiplicativity for two copies of $\Psi$.
    Dots represent modes, and each gray box containing dots represents a Gaussian state.
    (a) When the copies are decomposed separately, each term is a product of Gaussian states on the individual copies, and the cost is nearly maximal.
    (b) A joint decomposition can use the Gaussian Bell basis $\{\ket{B_w}\}$ (Sec.~\ref{sec:bell}), in which each mode of the first copy is paired with the corresponding mode of the second (lines).
    The coefficient $c_w$ of $\Psi^{\otimes2}$ is proportional to the expectation value of the Pauli operator $P_w$ in $\Psi$.
    It vanishes if $P_w$ anticommutes with at least one of the $r$ Pauli operators that constrain $\Psi$, i.e., if $w$ lies outside the subspace $L^\perp$ (Sec.~\ref{sec:subspace}).
    At most $|L^\perp|=2^{2N-r}$ coefficients are therefore nonzero, and by the Cauchy-Schwarz inequality, this number is an upper bound on the joint extent.
    Bottom: Resulting bounds.
    The extent of two copies is exponentially smaller than the product of the separate extents.
    For the fidelity, the single coefficient $c_0$ gives $F_G(\Psi^{\otimes2})\ge2^{-N}$, which is exponentially larger than $F_G(\Psi)^2\le2^{-2N+O(\log N)}$.}
  \label{fig:mechanism}
\end{figure*}

\subsection{Extent and fidelity of tensor powers}

Our second main result determines the extent and the fidelity of any fixed number of copies of $\Psi$ up to polynomial factors.
The estimate of the extent remains valid even if the decomposition is only approximate.
To state this precisely, for $\delta\in(0,1]$ we let $\xi_G^{\delta}(\phi)$ be the infimum of $\xi_G(\phi')$ over all normalized states $\phi'$ with $|\langle\phi'|\phi\rangle|^2\ge\delta$, so that $\xi_G^{1}=\xi_G$.

\begin{theorem}[Extent and fidelity of tensor powers]\label{thm:powers}
  Fix an integer $T\ge1$ and $\delta\in(0,1]$, and let $r=\lfloor N/5\rfloor$.
  For every sufficiently large $N$, the state $\Psi$ in Theorem~\ref{thm:violation} can be chosen such that, for all $1\le t\le T$,
  \begin{align}
    \log_2\xi_G(\Psi^{\otimes t}) & =tN-\lfloor t/2\rfloor\, r+O(\log N), \label{eq:main-extent} \\
    -\log_2F_G(\Psi^{\otimes t})  & =\lceil t/2\rceil\, N+O(\log N), \label{eq:main-fidelity}
  \end{align}
  and Eq.~\eqref{eq:main-extent} also holds with $\xi_G$ replaced by $\xi_G^{\delta}$.
  The constants in the $O(\log N)$ terms depend only on $T$ and $\delta$.
\end{theorem}

This theorem implies that decomposing the copies in pairs is optimal up to a polynomial factor.
The upper bound on the extent is obtained by grouping the copies in pairs, applying the decomposition of Fig.~\ref{fig:mechanism}(b) to each pair, and decomposing the remaining copy separately if $t$ is odd.
The matching lower bound shows that Gaussian states entangled across more than two copies improve on this decomposition by at most a polynomial factor, even if the decomposition only needs to approximate $\Psi^{\otimes t}$ with a fidelity of at least a fixed $\delta$.
In particular, the cases $t=1$ and $t=2$ show that Eq.~\eqref{eq:ratio-extent} holds with equality for this choice of $\Psi$, as stated in Eq.~\eqref{eq:intro}.

For two or more copies, the extent is exponentially larger than the inverse fidelity.
For $t=2$, for example, Theorem~\ref{thm:powers} gives
\begin{equation}
  \xi_G(\Psi^{\otimes2})\,F_G(\Psi^{\otimes2})=2^{4N/5+O(\log N)}.
  \label{eq:loose}
\end{equation}
By contrast, the inverse-fidelity bound~\eqref{eq:inverse-fidelity} is tight up to a polynomial factor for one copy of $\Psi$.

\section{Construction of the states and violation for two copies}
\label{sec:construction}

In this section, we construct the states $\Psi$ and prove Theorem~\ref{thm:violation}.
We draw the states at random from a subspace defined by commuting Pauli operators and show that their Gaussian fidelity is exponentially small with high probability, which makes the extent of one copy nearly maximal.
For two copies, we bound the extent from above by counting the nonzero coefficients in a suitable Gaussian basis.

\subsection{Subspaces defined by commuting Pauli operators}
\label{sec:subspace}

We label Pauli operators by binary vectors.
For $v=(x,z)$ in $V=\mathbb F_2^{2N}$, let $P_v=X^x Z^z$, where $X^x=\bigotimes_{j=1}^N X_j^{x_j}$, $Z^z=\bigotimes_{j=1}^N Z_j^{z_j}$, and $X_j$ and $Z_j$ are the Pauli operators in the occupation basis.
We also define a quadratic form $q$ and the associated bilinear form $\beta$ by
\begin{equation}
  q(v)=x\cdot z,\qquad
  \beta(v,w)=q(v+w)+q(v)+q(w).
  \label{eq:quadratic}
\end{equation}
The matrix $P_v$ is real, and it is symmetric with $P_v^2=I$ if $q(v)=0$ and antisymmetric if $q(v)=1$.
Two operators $P_v$ and $P_w$ commute if $\beta(v,w)=0$ and anticommute if $\beta(v,w)=1$.
For a subspace $L\subset V$, let $L^\perp$ be its orthogonal complement with respect to $\beta$, i.e., the set of all labels $w$ such that $P_w$ commutes with $P_v$ for every $v\in L$.

We now choose the operators that define the subspace.
Let $h=(0,\mathbf 1)$, so that $P_h$ is the total parity operator, and let $L\subset V$ be a subspace of dimension $r$ that contains $h$ and satisfies $q(v)=0$ for all $v\in L$.
By Eq.~\eqref{eq:quadratic}, $\beta$ then vanishes on $L$, so we have $L\subseteq L^\perp$ and the operators $P_v$ with $v\in L$ commute with each other.
For a basis $v_1=h,v_2,\ldots,v_r$ of $L$, the projector onto the common $+1$ eigenspace of $P_{v_1},P_{v_2},\ldots,P_{v_r}$ is
\begin{equation}
  \Pi=\prod_{j=1}^r\frac{I+P_{v_j}}{2}
  =2^{-r}\sum_{v\in L}s_vP_v,\qquad s_v\in\{1,-1\},
  \label{eq:projector}
\end{equation}
where the signs $s_v$ arise from reordering the products of Pauli operators.
The range of $\Pi$ is this eigenspace, i.e., the space of all states $\psi$ with $\Pi\ket\psi=\ket\psi$.
Its dimension is $D=2^{N-r}$, because the identity is the only term in Eq.~\eqref{eq:projector} with nonzero trace.
It lies in the even sector because $h\in L$, and it has a real orthonormal basis because $\Pi$ is real.
We choose $L$ at random by drawing the ordered basis $(v_1=h,v_2,\ldots,v_r)$ uniformly from all those that satisfy the above conditions.

\begin{lemma}\label{lem:subspace}
  Let $r=\lfloor N/5\rfloor$.
  There is a constant $c$ such that, with probability tending to one over $L$ as $N\to\infty$,
  \begin{equation}
    \max_{g\in\mathcal G_N}\langle g|\Pi|g\rangle\le N^{c}\,2^{-r},
    \label{eq:uniform}
  \end{equation}
  and every normalized state in the range of $\Pi$ has zero Majorana covariance matrix.
\end{lemma}

The first statement means that no Gaussian state has a much larger weight in the range of $\Pi$ than a typical even state.
Indeed, the average of $\langle\psi|\Pi|\psi\rangle$ over uniformly random even states $\psi$ is $2^{1-r}$, which agrees with the bound in Eq.~\eqref{eq:uniform} up to a polynomial factor.
For a fixed Gaussian state $g$, Wick's rule expresses each $\langle g|P_v|g\rangle$ with $v\in L$, up to a phase, as the Pfaffian of a submatrix of the covariance matrix of $g$, and this Pfaffian is small for most $v$.
The main difficulty is to show that a single subspace $L$ works for all Gaussian states simultaneously.
We prove Eq.~\eqref{eq:uniform} in Appendix~\ref{app:projector} as a special case of a bound for tensor powers.

The second statement means that the expectation value of every product of two distinct Majorana operators vanishes.
It follows from the random choice of $L$, as we show in Appendix~\ref{app:sampling}, and we use it for the participation entropies in Sec.~\ref{sec:entropies}.

\subsection{Random states with small Gaussian fidelity}

We define $\Psi$ as a random superposition of states in the range of $\Pi$.
Given a subspace $L$ for which the statements of Lemma~\ref{lem:subspace} hold, we fix a real orthonormal basis $\{\ket{e_i}\}_{i=1}^D$ of this range and set
\begin{equation}
  \ket{\Psi}=D^{-1/2}\sum_{i=1}^{D}\epsilon_i\ket{e_i},
  \label{eq:state}
\end{equation}
where the signs $\epsilon_i\in\{1,-1\}$ are independent and uniformly random.
Every such state is normalized and even, has real amplitudes, and has zero covariance matrix by Lemma~\ref{lem:subspace}.
It also satisfies $P_{v_j}\ket\Psi=\ket\Psi$ for $j=1,2,\ldots,r$, and we call these conditions the Pauli constraints.

The Gaussian fidelity of $\Psi$ is exponentially small with high probability.
For each $g\in\mathcal G_N$, averaging over the signs and using Eq.~\eqref{eq:uniform} gives
\begin{equation}
  \mathbb E|\langle g|\Psi\rangle|^2=D^{-1}\langle g|\Pi|g\rangle\le N^{c}\,2^{-N}.
  \label{eq:variance}
\end{equation}
Since the overlap $\langle g|\Psi\rangle$ is a sum of independent signs with fixed weights, it rarely exceeds its root-mean-square value by more than a polynomial factor.
To extend this estimate to all Gaussian states simultaneously, we use a finite net, i.e., a finite set of Gaussian states such that every Gaussian state is close to at least one of them.
A union bound controls the overlaps of $\Psi$ with all the states in the net, and the overlap with any other Gaussian state differs only slightly from one of these.
As we show in Appendix~\ref{app:concentration}, it follows that, with probability tending to one over the signs,
\begin{equation}
  F_G(\Psi)\le2^{-N+O(\log N)}.
  \label{eq:one-copy}
\end{equation}
A bound of the same form was obtained for Haar-random states with a similar argument in Ref.~\cite[Sec.~4]{CudbyStrelchuk2023}.
Since Lemma~\ref{lem:subspace} also holds with probability tending to one, for every sufficiently large $N$ we can fix $L$ and the signs such that the statements of the lemma and Eq.~\eqref{eq:one-copy} hold.
In the following, $\Psi$ denotes a state chosen in this way.

The extent of one copy of $\Psi$ is therefore nearly maximal.
The inverse-fidelity bound~\eqref{eq:inverse-fidelity} and Eq.~\eqref{eq:one-copy} give
\begin{equation}
  \xi_G(\Psi)\ge2^{N-O(\log N)}.
  \label{eq:one-copy-extent}
\end{equation}
By comparison, every even state has extent at most $2^{N-1}$, as one finds by expanding it in the $2^{N-1}$ even occupation vectors and applying the Cauchy-Schwarz inequality.

\subsection{A Gaussian Bell basis for two copies}
\label{sec:bell}

For two copies, we use a Gaussian basis in which the expansion coefficients are proportional to Pauli expectation values of one copy.
The measurement of two copies in this basis is known as Bell sampling.
Reference~\cite[Sec.~II F]{TarabungaBell2026} expresses its outcome probabilities in terms of Pauli operators and implements it with a Gaussian unitary.
Let $a_j$ and $b_j$ be the annihilation operators of mode $j$ in the first and second copies, respectively, and define
\begin{equation}
  \ket{B}=2^{-N/2}\prod_{j=1}^N(1+i a_j^\dagger b_j^\dagger)\ket{0}.
  \label{eq:bell}
\end{equation}
Expanding the product gives one term $2^{-N/2}\ket{x,x}$ for each occupation string $x$, multiplied by the phase $i^{|x|}(-1)^{|x|(|x|-1)/2}$, where $|x|$ is the number of particles in $x$.
The sign in this phase arises from moving the creation operators of the first copy in front of those of the second, and the phase equals one whenever $|x|$ is even.
Since all the terms have equal modulus, the reduced state of $\ket{B}$ on the first copy is maximally mixed.

The states $\ket{B_w}=(P_w\otimes I)\ket{B}$ for $w\in V$ form an orthonormal basis consisting of Gaussian states.
They are orthonormal because distinct Pauli operators are orthogonal in the trace inner product and the reduced state of $\ket B$ on the first copy is maximally mixed, and they form a basis because their number $2^{2N}$ equals the dimension of the two-copy space.
To show that they are Gaussian, we introduce the Majorana operators $A_{j,1},A_{j,2}$ and $B_{j,1},B_{j,2}$ of the two copies, with $a_j=(A_{j,1}+iA_{j,2})/2$ and $b_j=(B_{j,1}+iB_{j,2})/2$, and the Gaussian unitary
\begin{equation}
  U_B=\prod_{j=1}^N\exp\!\left(\frac{\pi}{4} A_{j,2} B_{j,1}\right).
  \label{eq:bell-unitary}
\end{equation}
This unitary prepares $\ket{B}$ from the vacuum, because its factors act on disjoint pairs of modes and $A_{j,2}B_{j,1}$ acts as $i a_j^\dagger b_j^\dagger$ on the vacuum of the $j$th pair.
Conjugation by each factor exchanges the two Majorana operators in its exponent up to signs, so $U_B^\dagger(P_w\otimes I)U_B$ is, up to a phase, a Majorana monomial and maps the vacuum to an occupation vector.
Up to a phase, each $\ket{B_w}$ is therefore the image of an occupation vector under the Gaussian unitary $U_B$, and hence it is Gaussian.
The Bell basis is thus, up to phases, the image of the occupation basis under $U_B$.

For any even state $\psi$ with real amplitudes, the expansion coefficients of $\psi^{\otimes2}$ in this basis are
\begin{equation}
  \langle B_w|\psi^{\otimes2}\rangle
    =2^{-N/2}\langle\psi|P_w^\dagger|\psi\rangle.
  \label{eq:bell-coeff}
\end{equation}
To obtain this expression, we note that only the terms of $\ket{B}$ with even $|x|$ contribute because $\psi$ is even, and that the phases of these terms equal one.
Since the amplitudes of $\psi$ are real, the overlap with the second copy then supplies the bra $\langle\psi|$ on the right side.
Each coefficient has modulus at most $2^{-N/2}$, and it vanishes when $q(w)=1$ because a real antisymmetric matrix has zero expectation value in a state with real amplitudes.

For the state $\Psi$, the Pauli constraints make most of these coefficients vanish.
If $w\notin L^\perp$, at least one of the operators $P_{v_j}$ anticommutes with $P_w$, and the constraint $P_{v_j}\ket\Psi=\ket\Psi$ then forces the expectation value of $P_w$ to vanish.
We therefore have
\begin{equation}
  w\notin L^\perp\quad\Longrightarrow\quad\langle B_w|\Psi^{\otimes2}\rangle=0.
  \label{eq:selection}
\end{equation}
Since $L^\perp$ has dimension $2N-r$, at most a fraction $2^{-r}$ of the coefficients of $\Psi^{\otimes2}$ are nonzero [Fig.~\ref{fig:mechanism}(b)].
If $w\in L$, the expectation value is $\pm1$, so the coefficient has the largest possible modulus $2^{-N/2}$.
Among the remaining labels in $L^\perp\setminus L$, about half satisfy $q(w)=1$, so their coefficients also vanish.

\subsection{Proof of the violation of multiplicativity}

We now combine these results to prove Theorem~\ref{thm:violation}.
For the extent, we count the nonzero coefficients of $\Psi^{\otimes2}$ in the Gaussian basis $\{\ket{B_w}\}$.
By Eq.~\eqref{eq:selection}, there are at most $|L^\perp|=2^{2N-r}$ of them.
By the Cauchy-Schwarz inequality and the normalization of $\Psi^{\otimes2}$, the square of the sum of their absolute values is at most their number, so
\begin{equation}
  \xi_G(\Psi^{\otimes2})\le2^{2N-r}.
  \label{eq:two-extent}
\end{equation}
Dividing this bound by the square of the lower bound in Eq.~\eqref{eq:one-copy-extent}, we obtain
\begin{equation}
  \frac{\xi_G(\Psi^{\otimes2})}{\xi_G(\Psi)^2}\le2^{-r+O(\log N)},
  \label{eq:ratio}
\end{equation}
which proves Eq.~\eqref{eq:ratio-extent} since $r=\lfloor N/5\rfloor$.

For the fidelity, the coefficient at $w=0$ in Eq.~\eqref{eq:bell-coeff} gives a lower bound for every even state $\psi$ with real amplitudes,
\begin{equation}
  F_G(\psi^{\otimes2})\ge|\langle B|\psi^{\otimes2}\rangle|^2=2^{-N}.
  \label{eq:two-fidelity}
\end{equation}
Applying this bound to $\Psi$ and dividing by the square of the upper bound in Eq.~\eqref{eq:one-copy}, we obtain Eq.~\eqref{eq:ratio-fidelity}, which completes the proof of Theorem~\ref{thm:violation}.

\section{Gaussian extent and fidelity of tensor powers}
\label{sec:powers}

In this section, we determine the extent and the fidelity of $\Psi^{\otimes t}$ up to polynomial factors and thereby prove Theorem~\ref{thm:powers}.
The upper bound on the extent follows from an expansion in a Gaussian basis, as for two copies.
For the lower bound, the inverse-fidelity bound is too weak when $t\ge2$, so we replace it with a bound based on the part of $\Psi^{\otimes t}$ that has small overlaps with all Gaussian states.
Throughout this section, we write $m=\lfloor t/2\rfloor$.
Here and in the following, the constants in $O_T(\cdot)$ depend only on $T$.

\subsection{Bounds from Gaussian basis expansions}
\label{sec:upper}

An expansion of $\Psi^{\otimes t}$ in a suitable Gaussian basis gives an upper bound on the extent.
We group the copies into $m$ pairs and use the Bell basis for each pair and, if $t$ is odd, the occupation basis for the remaining copy.
The products of these basis states form a Gaussian basis on $tN$ modes.
Since each pair has at most $|L^\perp|$ nonzero coefficients and the remaining copy has at most $2^N$, the number of nonzero coefficients of $\Psi^{\otimes t}$ in this basis is at most
\begin{equation}
  K_t=|L^\perp|^m\,2^{(t-2m)N}=2^{tN-mr}.
  \label{eq:support}
\end{equation}
By the same argument as for Eq.~\eqref{eq:two-extent}, we have $\xi_G(\Psi^{\otimes t})\le K_t$, and therefore also $\xi_G^\delta(\Psi^{\otimes t})\le K_t$.

The same basis gives a lower bound on the fidelity of $\psi^{\otimes t}$ for every even state $\psi$ with real amplitudes.
For each pair, the squared overlap with the Bell state $\ket{B}$ is $2^{-N}$ by Eq.~\eqref{eq:two-fidelity}, and for the remaining copy, at least one occupation vector has probability at least $2^{-N}$.
Taking the product of these Gaussian states, we obtain
\begin{equation}
  F_G(\psi^{\otimes t})\ge2^{-(t-m)N}.
  \label{eq:fidelity-lower}
\end{equation}

\subsection{Beyond the inverse-fidelity bound}
\label{sec:witness}

For $t\ge2$, the inverse-fidelity bound cannot match the upper bound $K_t$.
Indeed, Eq.~\eqref{eq:fidelity-lower} implies $F_G(\Psi^{\otimes t})^{-1}\le2^{(t-m)N}$, which is exponentially smaller than $K_t$.
We therefore generalize the inverse-fidelity bound, which we derived in Sec.~\ref{sec:results} by taking the inner product of a state $\phi$ with its decomposition into Gaussian states.
Taking the inner product of the decomposition with an arbitrary vector $W$ on $n$ modes instead, we obtain
\begin{equation}
  \xi_G(\phi)\ge\frac{|\langle W|\phi\rangle|^2}{\max_{g\in\mathcal G_n}|\langle g|W\rangle|^2}.
  \label{eq:witness}
\end{equation}
We call $W$ a witness for the extent of $\phi$.
The choice $W=\phi$ recovers the inverse-fidelity bound, but a vector that has a large overlap with $\phi$ and smaller overlaps with all Gaussian states gives a better bound.

For two copies, we obtain such a witness by removing a small part of $\Psi^{\otimes2}$.
By Eq.~\eqref{eq:state}, $\ket{\Psi}^{\otimes2}$ is a sum of the terms $D^{-1}\epsilon_i\epsilon_j\ket{e_i}\otimes\ket{e_j}$.
We remove the terms with $i=j$, in which the signs cancel, and define
\begin{equation}
  \ket{W_0}=\ket{\Psi}^{\otimes2}-\ket{W_1},\qquad
  \ket{W_1}=\frac1D\sum_{i=1}^D\ket{e_i}\otimes\ket{e_i}.
  \label{eq:two-copy-split}
\end{equation}
In the Bell basis, this step removes exactly the terms with labels in $L$.
To see this, we note that $\sum_i\ket{e_i}\otimes\ket{e_i}=2^{N/2}(\Pi\otimes I)\ket{B}$, because the basis $\{\ket{e_i}\}$ is real and the range of $\Pi$ lies in the even sector.
Expanding the projector as in Eq.~\eqref{eq:projector} then gives
\begin{equation}
  \ket{W_1}=2^{-N/2}\sum_{v\in L}s_v\ket{B_v}.
  \label{eq:w1-bell}
\end{equation}
Thus, $W_1$ is the part of the Bell expansion of $\Psi^{\otimes2}$ with labels in $L$, and $W_0$ is the part with labels in $L^\perp\setminus L$.

Removing $W_1$ hardly changes the state but exponentially reduces its largest overlap with Gaussian states.
The squared norm of $W_1$ is only $1/D$, so that $\langle W_0|\Psi^{\otimes2}\rangle=1-1/D$, but $W_1$ contains the large coefficients that determine the fidelity.
To bound the overlaps of $W_0$, we fix $g\in\mathcal G_{2N}$ and average over the signs.
The products $\epsilon_i\epsilon_j$ with $i<j$ are orthonormal under this average, and combining the two orderings of each pair of indices gives
\begin{equation}
  \mathbb E|\langle g|W_0\rangle|^2
  \le\frac{2}{D^2}\langle g|\Pi^{\otimes2}|g\rangle
  \le N^{O(1)}\,2^{-2N+r}.
  \label{eq:two-copy-moment}
\end{equation}
In the last step, we used $\Pi^{\otimes2}\le\Pi\otimes I$ and Eq.~\eqref{eq:uniform}, which applies because the reduced state of $g$ on the first copy is a mixture of pure Gaussian states.
In Sec.~\ref{sec:overlaps}, we show that this bound holds uniformly over $g$ up to a polynomial factor.
With $W=W_0$, the lower bound in Eq.~\eqref{eq:witness} then matches the upper bound in Eq.~\eqref{eq:two-extent} up to a polynomial factor.

\subsection{Overlaps with Gaussian states on multiple copies}
\label{sec:overlaps}

To extend this argument to general $t$, we split $\Psi^{\otimes t}$ into components according to how often the basis indices repeat.
By Eq.~\eqref{eq:state}, $\Psi^{\otimes t}$ is a sum of terms labeled by index tuples $(i_1,i_2,\ldots,i_t)$.
We group these terms by the number of distinct indices that occur an odd number of times in the tuple, and let $W_j$ be the sum of the terms for which this number is $t-2j$, so that
\begin{equation}
  \ket{\Psi}^{\otimes t}=\sum_{j=0}^{m}\ket{W_j}.
  \label{eq:split}
\end{equation}
In particular, $W_0$ is the sum of the terms whose indices are all distinct, and for $t=2$ we recover Eq.~\eqref{eq:two-copy-split}.

The norms of these components decrease exponentially with $j$.
Since different tuples give orthogonal vectors, the norms do not depend on the signs, and $\|W_j\|^2$ is $D^{-t}$ times the number of tuples in $W_j$.
For a given set of $t-2j$ indices that occur an odd number of times, there are at most $t!\,D^j$ tuples, because each of them is an ordering of these indices together with $j$ pairs of equal indices.
There are at most $D^{t-2j}$ such sets, so we have
\begin{equation}
  \|W_j\|^2\le t!\,D^{-j},\qquad
  \|W_0\|^2=\prod_{k=0}^{t-1}\left(1-\frac kD\right).
  \label{eq:norms}
\end{equation}

To bound the overlaps of the components $W_j$ with Gaussian states, we first generalize Eq.~\eqref{eq:uniform} to tensor powers.

\begin{lemma}\label{lem:projector}
  Fix $T\ge1$ and let $r=\lfloor N/5\rfloor$.
  There is a constant $c_T$ such that, with probability tending to one over $L$ as $N\to\infty$, for all $1\le t\le T$,
  \begin{equation}
    \max_{g\in\mathcal G_{tN}}\langle g|\Pi^{\otimes t}|g\rangle\le N^{c_T}\,2^{-\lceil t/2\rceil r}.
    \label{eq:projector-bound}
  \end{equation}
\end{lemma}

The exponent in this lemma is the one obtained by entangling the copies in pairs.
If $g$ is a product of Gaussian states on the $t$ copies, Eq.~\eqref{eq:uniform} bounds $\langle g|\Pi^{\otimes t}|g\rangle$ by $2^{-tr}$ up to a polynomial factor.
This expectation value can be larger for entangled Gaussian states, because satisfying the constraints on one copy may enforce them on another.
For example, the Bell state $\ket{B}$ satisfies $\langle B|\Pi^{\otimes2}|B\rangle=2^{-r}$.
Lemma~\ref{lem:projector} shows that entangling more than two copies gives no further exponential gain.
We prove it in Appendix~\ref{app:projector} by counting the independent constraints in each term of the expansion of $\Pi^{\otimes t}$.

With this lemma, we can bound the overlaps of all the components $W_j$ uniformly over Gaussian states.
We prove the following bound in Appendix~\ref{app:concentration}.

\begin{lemma}\label{lem:overlap}
  Suppose that the bound in Lemma~\ref{lem:projector} holds for $L$.
  With probability tending to one over the signs in Eq.~\eqref{eq:state}, for all $1\le t\le T$ and $0\le j\le\lfloor t/2\rfloor$,
  \begin{equation}
    \max_{g\in\mathcal G_{tN}}|\langle g|W_j\rangle|^2\le N^{O_T(1)}\,\frac{D^j}{K_t}.
    \label{eq:overlap}
  \end{equation}
\end{lemma}

This lemma contains the bounds discussed above as special cases.
For $t=1$, the only component is $W_0=\Psi$ and $K_1=2^N$, so Eq.~\eqref{eq:overlap} reduces to Eq.~\eqref{eq:one-copy}.
For $t=2$ and $j=0$, it is the uniform version of Eq.~\eqref{eq:two-copy-moment}, since $K_2=2^{2N-r}$.

\subsection{Matching bounds on extent and fidelity}
\label{sec:matching}

We now prove Theorem~\ref{thm:powers}.
For every sufficiently large $N$, we can choose $L$ and the signs such that the statements of Lemma~\ref{lem:subspace} and the bounds in Lemmas~\ref{lem:projector} and~\ref{lem:overlap} hold.
For the extent, it suffices to prove the lower bound for approximate decompositions, because $\xi_G\ge\xi_G^\delta$.
Let $\phi$ be a normalized state with $|\langle\phi|\Psi^{\otimes t}\rangle|^2\ge\delta$.
By Eq.~\eqref{eq:norms}, we have $\|\Psi^{\otimes t}-W_0\|=O_T(D^{-1/2})$ and hence $|\langle W_0|\phi\rangle|\ge\sqrt\delta-O_T(D^{-1/2})$.
Using $W_0$ as the witness in Eq.~\eqref{eq:witness} and bounding its overlaps by Eq.~\eqref{eq:overlap} with $j=0$, we obtain
\begin{equation}
  \xi_G(\phi)\ge\frac{\delta K_t}{N^{O_T(1)}}
  \label{eq:extent-lower}
\end{equation}
for sufficiently large $N$.
Together with the upper bound $K_t$ from Sec.~\ref{sec:upper}, this proves Eq.~\eqref{eq:main-extent} for both $\xi_G$ and $\xi_G^\delta$.

For the fidelity, we add the overlaps of the components $W_j$.
The bound in Eq.~\eqref{eq:overlap} is largest for $j=m$, so we have
\begin{equation}
  F_G(\Psi^{\otimes t})\le N^{O_T(1)}\frac{D^m}{K_t}=N^{O_T(1)}\,2^{-(t-m)N}.
  \label{eq:fidelity-upper}
\end{equation}
Together with Eq.~\eqref{eq:fidelity-lower} for $\psi=\Psi$, this proves Eq.~\eqref{eq:main-fidelity} and completes the proof of Theorem~\ref{thm:powers}.

This proof shows that, for $t\ge2$, the extent and the fidelity are determined by different components of $\Psi^{\otimes t}$.
The extent is determined by $W_0$, which carries almost all of the norm, whereas the fidelity is determined by $W_m$, which has an exponentially small norm but the largest overlaps with Gaussian states.

\section{Participation entropies in Gaussian bases}
\label{sec:entropies}

The estimates of the previous sections also apply to the participation entropies in Gaussian bases introduced in Ref.~\cite{Tarabunga2026}.
For the states $\Psi$, we show that these entropies are strictly subadditive, determine them up to $O(\log N)$ for every R\'enyi order, and explain why their dependence on the order changes at order two.

\subsection{Natural-orbital participation entropies}

The participation entropies quantify how widely a state spreads over a Gaussian basis.
Here, a Gaussian basis is the image of the occupation basis under a Gaussian unitary, such as the Bell basis of Sec.~\ref{sec:bell}.
For a pure state $\psi$ and a Gaussian basis $\{\ket{g_a}\}$, we consider the probabilities $p_a=|\langle g_a|\psi\rangle|^2$ and their R\'enyi entropy $H_\alpha=(1-\alpha)^{-1}\log_2\sum_ap_a^\alpha$, which is defined by its limits at $\alpha=1$ and $\alpha=\infty$.
Reference~\cite{Tarabunga2026} considers two ways of optimizing the basis.
The entropy $\MOG(\psi)$ is the minimum of $H_\alpha$ over all Gaussian bases, and the natural-orbital participation entropy $\MNO(\psi)$ is the minimum over the Gaussian bases that put the covariance matrix of $\psi$ into normal form.
The modes of such a basis are the natural orbitals of $\psi$.
If the eigenvalues of the covariance matrix are nondegenerate, the natural orbitals are essentially unique, so the second minimization matters only in the presence of degeneracies.

For the states $\Psi$, the two entropies coincide.
Since the covariance matrix of $\Psi$ vanishes, every Gaussian basis puts it into normal form.
The covariance matrix of a product of even states is the direct sum of those of the individual states, so it also vanishes for $\Psi^{\otimes t}$.
For all $t\ge1$, we therefore have
\begin{equation}
  \MNO(\Psi^{\otimes t})=\MOG(\Psi^{\otimes t}).
  \label{eq:same-entropy}
\end{equation}

\subsection{Strict subadditivity at all R\'enyi orders}

Both entropies are subadditive under tensor products, but Ref.~\cite[Appendix C.1]{Tarabunga2026} left open whether the inequality for $\MNO$ can be strict when the covariance matrices of the two states share an eigenvalue.
We now show that it can, using two copies of $\Psi$.
For one copy, the largest probability in every Gaussian basis is at most $F_G(\Psi)$, so for every $0\le\alpha\le\infty$ we have
\begin{equation}
  \MNO(\Psi)\ge-\log_2F_G(\Psi)\ge N-O(\log N).
  \label{eq:entropy-one}
\end{equation}
For two copies, at most $2^{2N-r}$ of the probabilities in the Bell basis are nonzero, so $\MNO(\Psi^{\otimes2})\le2N-r$.
Combining the two bounds, we obtain
\begin{equation}
  2\MNO(\Psi)-\MNO(\Psi^{\otimes2})\ge r-O(\log N)
  \label{eq:participation-gap}
\end{equation}
at every R\'enyi order, from the logarithm of the support size at $\alpha=0$ to the min-entropy at $\alpha=\infty$.
Since the two copies are identical, their covariance matrices share all their eigenvalues, so this result answers the open question.

\subsection{Dependence on the R\'enyi order}

The bound in Eq.~\eqref{eq:participation-gap} concerns only the difference between the entropies.
Using the estimates of Sec.~\ref{sec:powers}, we now determine the entropies themselves.

\begin{theorem}[Participation entropies of tensor powers]\label{thm:entropy}
  Fix $T\ge1$ and let $r=\lfloor N/5\rfloor$.
  The state $\Psi$ in Theorem~\ref{thm:powers} can be chosen such that, for all $1\le t\le T$, the entropy $\MNO(\Psi^{\otimes t})$ equals
  \begin{equation}
    \begin{cases}
      tN-mr+O(\log N),                           & 0\le\alpha\le2,      \\[4pt]
      (t-m)N+\dfrac{m(N-r)}{\alpha-1}+O(\log N), & 2\le\alpha\le\infty,
    \end{cases}
    \label{eq:main-entropy}
  \end{equation}
  where $m=\lfloor t/2\rfloor$ and the fraction is understood to be zero at $\alpha=\infty$.
  The constants in the $O(\log N)$ terms depend only on $T$ and not on $\alpha$.
\end{theorem}

\begin{proof}
  By Eq.~\eqref{eq:same-entropy}, $\MNO(\Psi^{\otimes t})$ is the minimum of $H_\alpha$ over all Gaussian bases.
  We begin with the upper bounds, for which we use the Gaussian basis of Sec.~\ref{sec:upper}.
  At most $K_t$ probabilities are nonzero in this basis, so $H_\alpha\le\log_2K_t=tN-mr$ at every order.
  For $\alpha>2$, we obtain a better bound from the labels in $L$.
  For each pair, there are $2^r$ such labels, each with probability $2^{-N}$, and keeping only their contribution to $\sum_wp_w^\alpha$ gives
  \begin{equation}
    H_\alpha\le\frac{1}{1-\alpha}\log_2\!\left(2^{r}2^{-\alpha N}\right)
    =N+\frac{N-r}{\alpha-1}.
    \label{eq:entropy-upper}
  \end{equation}
  Since the R\'enyi entropy is additive for product distributions, adding the contributions of the $m$ pairs and, if $t$ is odd, at most $N$ bits for the remaining copy gives the second line of Eq.~\eqref{eq:main-entropy} as an upper bound.

  For the lower bounds, let $p_a=|\langle g_a|\Psi^{\otimes t}\rangle|^2$ be the probabilities in an arbitrary Gaussian basis $\{\ket{g_a}\}$.
  From Eqs.~\eqref{eq:split}, \eqref{eq:norms}, and~\eqref{eq:overlap}, we obtain
  \begin{equation}
    \begin{aligned}
      \sum_ap_a^2 & \le(m+1)^3\sum_{j=0}^m\|W_j\|^2\max_a|\langle g_a|W_j\rangle|^2 \\
                  & \le\frac{N^{O_T(1)}}{K_t}.
    \end{aligned}
    \label{eq:collision}
  \end{equation}
  Here, the factors $D^{-j}$ from the norms cancel the factors $D^j$ from the overlaps, so the bounds for all the components are of the same order.
  It follows that $H_2\ge\log_2K_t-O(\log N)$, and since $H_\alpha$ is nonincreasing in $\alpha$, the same lower bound holds for all $0\le\alpha\le2$.

  For $\alpha>2$, every probability $p_a$ is at most $F_G(\Psi^{\otimes t})$, so $\sum_ap_a^\alpha\le F_G(\Psi^{\otimes t})^{\alpha-2}\sum_ap_a^2$.
  Together with Eqs.~\eqref{eq:fidelity-upper} and~\eqref{eq:collision}, this gives
  \begin{equation}
    \begin{aligned}
      H_\alpha & \ge\frac{(\alpha-2)(t-m)N+tN-mr}{\alpha-1}-O(\log N) \\
               & =(t-m)N+\frac{m(N-r)}{\alpha-1}-O(\log N),
    \end{aligned}
    \label{eq:entropy-lower}
  \end{equation}
  uniformly in $\alpha$, and the limit $\alpha\to\infty$ gives the bound for the min-entropy.
\end{proof}

Figure~\ref{fig:entropy}(b) shows the resulting entropy density, i.e., the entropy divided by $N$, for two copies.
Up to $O(\log N)$, the difference in Eq.~\eqref{eq:participation-gap} equals $r$ for all $\alpha\le2$, then increases with $\alpha$, and reaches $N$ for the min-entropy.
In the limit of large $N$, the entropy density is continuous at $\alpha=2$, but its slope jumps from $0$ to $-4/5$.

\begin{figure}[t]
  \centering
  \definecolor{entropytext}{HTML}{1C2733}
  \definecolor{entropymuted}{HTML}{485765}
  \definecolor{entropyguide}{HTML}{9AA6B1}
  \definecolor{entropymanytext}{HTML}{184F83}
  \definecolor{entropyfewtext}{HTML}{9A411E}
  \begin{tikzpicture}[
      x=1cm,y=1cm,font=\small,text=entropytext,
      panel letter/.style={anchor=west,font=\small\bfseries,inner sep=0pt},
      curve label/.style={font=\footnotesize,inner sep=2pt},
      transition guide/.style={densely dotted,draw=entropyguide,line width=0.6pt}]
    \path[use as bounding box] (0,-0.28) rectangle (8.64,7.71);
    \pgfplotsset{entropy axis/.style={
          width=7.28cm,scale only axis,anchor=south west,
          xmin=0,xmax=6,
          axis lines=left,axis line style={-,entropymuted,line width=0.45pt},
          tick style={entropymuted,line width=0.45pt},tick align=outside,
          ticklabel style={font=\footnotesize},label style={font=\small},
          clip=false}}

    \node[panel letter] at (0.07,7.54) {(a)};
    \begin{axis}[
        entropy axis,at={(1.19cm,4.40cm)},height=3.08cm,
        ymin=-9.5,ymax=2.5,xtick=\empty,ytick={-8,-4,0},
        ylabel={$\frac{1}{N}\log_2\sum_{w\in A}p_w^\alpha$}]
      \coordinate (upper guide end) at (axis cs:2,-9.5);
      \draw[transition guide] (upper guide end) to (axis cs:2,-1.8);
      \addplot[few!62,line width=0.85pt] coordinates {(0,0.2) (2,-1.8)};
      \addplot[many!62,line width=0.85pt] coordinates {(2,-1.8) (6,-9)};
      \addplot[many,line width=1.5pt] coordinates {(0,1.8) (2,-1.8)};
      \addplot[few,line width=1.5pt] coordinates {(2,-1.8) (6,-5.8)};
      \filldraw[draw=entropytext,fill=white,line width=0.55pt] (axis cs:2,-1.8) circle[radius=1.5pt];
      \node[curve label,anchor=south west,text=entropymanytext] at (axis cs:0.24,1.41) {$A=L^\perp\setminus L$};
      \node[curve label,anchor=south west,text=entropyfewtext] at (axis cs:4.69,-4.48) {$A=L$};
    \end{axis}

    \node[panel letter] at (0.07,4.04) {(b)};
    \begin{axis}[
        entropy axis,at={(1.19cm,0.77cm)},height=3.23cm,
        ymin=0.85,ymax=2.17,xtick={0,2,4,6},ytick={1,1.4,1.8,2},
        xlabel={R\'enyi order $\alpha$},ylabel={$\MNO/N$ (bits)}]
      \coordinate (lower guide end) at (axis cs:2,2.17);
      \draw[transition guide] (axis cs:2,0.85) to (lower guide end);
      \addplot[entropyguide,line width=0.5pt] coordinates {(0,1) (6,1)};
      \addplot[entropymuted,densely dashed,line width=0.9pt] coordinates {(0,2) (6,2)};
      \addplot[few,line width=1.5pt,domain=2:6,samples=120] {1+0.8/(x-1)};
      \addplot[many,line width=1.5pt] coordinates {(0,1.8) (2,1.8)};
      \filldraw[draw=entropytext,fill=white,line width=0.55pt] (axis cs:2,1.8) circle[radius=1.5pt];
      \node[curve label,anchor=south east] at (axis cs:5.97,2.012) {Separate copies};
      \node[curve label,anchor=south east] at (axis cs:5.97,1.23) {Joint basis};
      \node[curve label,anchor=north east,text=entropymuted] at (axis cs:5.97,0.99) {$\alpha\to\infty$};
    \end{axis}

    \draw[transition guide] (upper guide end) to (lower guide end);
  \end{tikzpicture}
  \caption{Change in the participation entropies of two copies at R\'enyi order two, shown for $r=\lfloor N/5\rfloor$ to leading order in $N$.
    (a) Exponents of the contributions of the two groups of Bell labels, $A=L^\perp\setminus L$ (blue) and $A=L$ (orange), to the sum $\sum_wp_w^\alpha$, where $p_w=|\langle B_w|\Psi^{\otimes2}\rangle|^2$.
    Thick segments mark the group that dominates the sum, and the circle marks the crossing at $\alpha=2$.
    (b) Entropy density of two copies from Theorem~\ref{thm:entropy} (solid), compared with twice the entropy density of one copy (dashed).
    The color of the solid curve indicates the dominant group in (a), and its slope changes abruptly at $\alpha=2$ (dotted line).
    The thin horizontal line shows the limit $\alpha\to\infty$, which is set by the Gaussian fidelity.}
  \label{fig:entropy}
\end{figure}

\subsection{Origin of the transition at order two}

The change at order two can be understood from the Bell basis, in which the probabilities $p_w$ of two copies form two groups.
The first group consists of the $2^r$ labels in $L$, each of which has probability $2^{-N}$, and its total weight is only $1/D$.
The second group consists of the labels in $L^\perp\setminus L$, which make up the component $W_0$ and carry the remaining weight.
By Eq.~\eqref{eq:overlap} with $j=0$, each label in the second group has probability at most $N^{O(1)}\,2^{-2N+r}$.
Since this group has fewer than $2^{2N-r}$ labels, all but a vanishing fraction of its weight lies on labels whose probability equals $2^{-2N+r}$ up to a polynomial factor.

The R\'enyi order determines which of the two groups dominates the sum $\sum_wp_w^\alpha$.
To leading exponential order, the first and second groups contribute
\begin{equation}
  2^{r-\alpha N}\qquad\text{and}\qquad 2^{(1-\alpha)(2N-r)}
  \label{eq:two-groups}
\end{equation}
to this sum, respectively.
The exponents agree at $\alpha=2$ for every value of $r$, as illustrated for $r=\lfloor N/5\rfloor$ in Fig.~\ref{fig:entropy}(a).
For $\alpha<2$, the many small probabilities of the second group dominate, and the entropy density is independent of $\alpha$.
For $\alpha>2$, the few large probabilities of the first group dominate, and the entropy density decreases toward the value set by the fidelity [Fig.~\ref{fig:entropy}(b)].

By Theorem~\ref{thm:entropy}, this change persists after minimization over all Gaussian bases, but it need not occur in every fixed basis.
For example, the states $\Psi$ constructed in Sec.~\ref{sec:circuits} have equal probabilities on all even occupation strings, so their entropy in the occupation basis is independent of $\alpha$.

\section{Preparation and particle number conservation}
\label{sec:extensions}

The construction above uses an exponential number $2^{N-r}$ of independent signs, and the resulting states are in general superpositions of different particle numbers.
In this section, we address both points.
We first replace the independent signs with pseudorandom ones, so that the states can be prepared by circuits of polynomial size, and then project the states onto a fixed particle number to obtain the violation at half filling.

\subsection{Preparation by polynomial-size quantum circuits}
\label{sec:circuits}

To prepare $\Psi$ efficiently, we choose pseudorandom signs and a convenient basis in Eq.~\eqref{eq:state}.
For the signs, limited independence is sufficient, because the proof of Lemma~\ref{lem:overlap} uses only moments of order at most $2p$, with $p=N^4$, of polynomials of degree at most $T$ in the signs.
The lemma therefore also holds for $k$-wise independent signs with $k=2pT$, i.e., signs of which any $k$ are independent and uniformly random, and this $k$ is polynomial in $N$.
To generate such signs, we identify the $D$ indices with the elements of the finite field of size $D$ and evaluate a uniformly random polynomial of degree less than $k$ over this field at each index.
A fixed nonzero linear functional to $\mathbb F_2$ then maps each value to a sign.
By polynomial interpolation, the values at any $k$ distinct indices are independent and uniformly random.

For the basis, we use the fact that each operator $P_v$ with $v=(x,z)$ flips a fixed set of bits, since it maps $\ket w$ to $\pm\ket{w+x}$.
With probability tending to one, $0$ and $h$ are the only labels in $L$ that flip no bits, i.e., that have $x=0$ (see Appendix~\ref{app:diagonal}).
The strings $x$ of the labels $v_2,v_3,\ldots,v_r$ are then linearly independent, and they span a space $E$ of dimension $r-1$, which contains only even strings because the operators $P_{v_j}$ commute with parity.
We choose a complement of $E$ within the space of even strings, and for each $w$ in this complement we define
\begin{equation}
  \ket{e_w}=2^{-(r-1)/2}\prod_{j=2}^r(I+P_{v_j})\ket{w}.
  \label{eq:coset-basis}
\end{equation}
This state is a superposition of the strings in the coset $w+E$ with amplitudes of equal modulus.
Since the cosets partition the even strings, the states $\ket{e_w}$ form a real orthonormal basis of the range of $\Pi$, and the amplitude of the resulting state $\Psi$ on every even string has modulus $2^{-(N-1)/2}$.

With these choices, $\Psi$ can be prepared by a circuit of polynomial size.
The sign of each amplitude can be computed in polynomial time.
Linear elimination finds the string $w$ and the operators $P_{v_j}$ whose product maps $w$ to the given string, multiplying these operators gives the sign of the amplitude in $\ket{e_w}$, and evaluating the polynomial gives the sign $\epsilon_w$.
The circuit prepares the uniform superposition of all even strings, computes the sign reversibly in an auxiliary register, applies it as a phase, and uncomputes the register.

The circuit itself can also be found efficiently.
To sample the constraints, we draw each label uniformly from the orthogonal complement of the span of the labels chosen so far, and we reject it if it lies in this span or if $q$ does not vanish on it.
By Eq.~\eqref{eq:choices}, each draw is accepted with probability at least $1/2$.
If we stop after $N$ draws for each label, the running time is polynomial and the failure probability increases by at most $r2^{-N}$.
A randomized classical algorithm can therefore find, in polynomial time, a circuit whose output state satisfies Theorems~\ref{thm:violation}--\ref{thm:entropy} with probability tending to one.

\subsection{Violation of multiplicativity at half filling}
\label{sec:half}

We now show that the same violation occurs for states with a fixed number of particles.

\begin{theorem}[Half filling]\label{thm:half}
  Fix $T\ge1$ and $\delta\in(0,1]$, and let $N$ be a sufficiently large multiple of four.
  There is a normalized state $\Phi$ on $N$ modes with real amplitudes, exactly $N/2$ particles, and zero Majorana covariance matrix that satisfies the estimates of Theorems~\ref{thm:violation} and~\ref{thm:powers}.
\end{theorem}

In these estimates, the Gaussian states in the decompositions are arbitrary and need not conserve the particle number.

\begin{proof}
  We obtain $\Phi$ by projecting $\Psi$ onto $N/2$ particles and onto an eigenspace of a particle-hole transformation.
  Let $\Psi$ be a state constructed as in Sec.~\ref{sec:circuits} for which Theorem~\ref{thm:powers} and the bounds in Lemma~\ref{lem:overlap} hold.
  Let $P$ be the projector onto $N/2$ particles, and let $C$ be the ordered product of the $N$ real Majorana operators $a_j+a_j^\dagger$.
  Since $N$ is divisible by four, $C$ is a real symmetric involution that commutes with $P$ and satisfies $Ca_jC=-a_j^\dagger$, so it exchanges particles and holes.
  We define $\ket\Phi=p_0^{-1/2}QP\ket\Psi$ with $Q=(I\pm C)/2$ and $p_0=\|QP\Psi\|^2$, where we choose the sign in $Q$ that maximizes $p_0$.
  Since all even strings have equal weight in $\Psi$ and $N/2$ is even, we have
  \begin{equation}
    p_0\ge\frac12\|P\Psi\|^2=2^{-N}\binom{N}{N/2}=\Omega(N^{-1/2}).
    \label{eq:half-weight}
  \end{equation}

  The symmetry under $C$ implies that the covariance matrix of $\Phi$ vanishes.
  Since $\Phi$ has real amplitudes and is an eigenvector of $C$, we have
  \begin{equation}
    \langle a_i^\dagger a_j\rangle=\langle a_ia_j^\dagger\rangle=\delta_{ij}-\langle a_j^\dagger a_i\rangle=\delta_{ij}-\langle a_i^\dagger a_j\rangle,
    \label{eq:half-correlator}
  \end{equation}
  and thus $\langle a_i^\dagger a_j\rangle=\delta_{ij}/2$.
  The anomalous correlators $\langle a_ia_j\rangle$ vanish because the particle number is fixed.

  To transfer the upper bounds on the extent and the fidelity from $\Psi$ to $\Phi$, we write both projectors as linear combinations of Gaussian unitaries in which the absolute values of the coefficients sum to one.
  For $Q$, this is possible because $C$ is an even Majorana monomial and hence a Gaussian unitary.
  For $P$, we use the Fourier representation
  \begin{equation}
    P=\frac1{N+1}\sum_{k=0}^N\exp\!\left(\frac{2\pi ik}{N+1}\Bigl(\hat n-\frac N2\Bigr)\right),
    \label{eq:fourier}
  \end{equation}
  where $\hat n$ is the total number operator.
  Let $R=p_0^{-t/2}(QP)^{\otimes t}$, so that $\Phi^{\otimes t}=R\Psi^{\otimes t}$.
  Applying $R$ to a Gaussian decomposition increases the sum of the absolute values of its coefficients by a factor of at most $p_0^{-t/2}=N^{O_T(1)}$.
  Similarly, applying $R$ to a vector increases its largest overlap with Gaussian states by at most the same factor.
  The upper bounds for $\Psi^{\otimes t}$ therefore also hold for $\Phi^{\otimes t}$ up to polynomial factors.

  For the lower bound on the extent, we use $RW_0$ as the witness in place of $W_0$.
  Its distance from $\Phi^{\otimes t}$ is at most $N^{O_T(1)}D^{-1/2}$, and its overlaps with Gaussian states are at most $N^{O_T(1)}K_t^{-1/2}$, so the argument for Eq.~\eqref{eq:extent-lower} applies.
  The lower bound on the fidelity in Eq.~\eqref{eq:fidelity-lower} applies to $\Phi$ because $\Phi$ is even and has real amplitudes.
  This proves the estimates of Theorem~\ref{thm:powers}, and those of Theorem~\ref{thm:violation} follow from the cases $t=1$ and $t=2$, since we may assume $T\ge2$.
\end{proof}

The state $\Phi$ can also be prepared efficiently.
Measuring first the particle number and then $C$ in the state $\Psi$ yields $\Phi$ with probability $p_0=\Omega(N^{-1/2})$, so a polynomial number of repetitions suffices.
We have not determined the participation entropies of $\Phi$, because the projection does not necessarily preserve the small number of nonzero coefficients in the Bell basis.

\section{Discussion}
\label{sec:discussion}

We have resolved the open problem of whether the fermionic Gaussian extent is multiplicative by constructing states that violate multiplicativity exponentially, even for two copies of a single state.
The violation arises because the Pauli constraints make most coefficients of two copies vanish in a basis of entangled Gaussian states, while the overlap of one copy with every Gaussian state remains nearly as small as possible.
The Gaussian fidelity of these states also violates multiplicativity exponentially, with the largest exponent possible for even states.
In addition, we have shown that the natural-orbital participation entropies can be strictly subadditive at every R\'enyi order when the covariance matrices of the two states share eigenvalues, which resolves another open problem.

For classical simulation, our results imply that a cost estimate based on separate decompositions of the inputs can be exponentially too large.
If the cost is proportional to the extent, decomposing two copies of $\Psi$ jointly reduces it from about $2^{2N}$ to about $2^{9N/5}$.
The cost nevertheless remains exponential in $N$.

For a fixed number of copies and large $N$, we have shown that decomposing the copies in pairs is optimal up to a polynomial factor.
Much less is known in the opposite limit, where the number of copies $t$ grows at fixed $N$.
Decomposing the copies in pairs then gives the upper bound
\begin{equation}
  \lim_{t\to\infty}\frac1t\log_2\xi_G(\Psi^{\otimes t})\le N-\frac r2
  \label{eq:regularized}
\end{equation}
on the regularized extent, where the limit exists by submultiplicativity, but our lower bounds do not apply.
Reference~\cite[Theorem~1]{Wei2026} shows that, for every non-Gaussian state $\psi$ of definite parity, the number of Gaussian states needed to approximate $\psi^{\otimes t}$ within a fixed error grows exponentially with $t$.
Since this number is at most a constant times the extent~\cite[Theorem~4.1]{DiasKoenig2024}, the limit in Eq.~\eqref{eq:regularized} is positive, but its value is not known.
It is an open question whether decompositions entangled across many copies eventually become cheaper than those that treat the copies in pairs.

Several other questions about the violation remain open.
First, the smallest number of modes at which multiplicativity fails is not known.
If both states have definite parity, the result for four-mode parity eigenstates~\cite{ReardonSmith2024} implies that each of them must have more than four modes.
Second, the largest possible violation for the extent is unknown.
The fraction $1/5$ in our exponent comes from the proof of Lemma~\ref{lem:projector}, which applies to $r=\lfloor\rho N\rfloor$ for any fixed $0<\rho\le1/5$, and we have not optimized it.
Third, it is not known whether our states also violate multiplicativity of the Gaussian rank, i.e., the smallest number of Gaussian states in a decomposition.
Our upper bounds count nonzero coefficients and therefore also apply to the rank, but a sufficiently strong lower bound on the rank of one copy is missing.
The exponential lower bounds on the rank in Refs.~\cite{Wei2026,ReardonSmith2026} concern tensor products of many states and give no such bound for a single copy of $\Psi$.
Finally, at half filling, it would be interesting to study how the extent behaves when the decomposition is restricted to Slater determinants, i.e., to Gaussian states with a fixed particle number.

\appendix

\section{Random Pauli constraints}
\label{app:sampling}

In this appendix, we describe how we sample the subspace $L$ and prove two properties that hold with probability tending to one.
First, $0$ and $h$ are the only labels in $L$ that correspond to diagonal Pauli operators, which we use in Sec.~\ref{sec:circuits}.
Second, the covariance matrix of every state in the range of $\Pi$ vanishes, which is the second statement of Lemma~\ref{lem:subspace}.

\subsection{Sampling commuting Pauli operators}

We generate the ordered basis of $L$ step by step.
Starting from $S=\Span(h)$, we repeatedly draw a uniformly random $v\in S^\perp\setminus S$ with $q(v)=0$ and add it to the span $S$, until $S$ has dimension $r$.
When $S$ has dimension $k$, the number of choices for $v$ is
\begin{equation}
  A_k=2^{2N-k-1}+2^{N-1}-2^k\ge2^{2N-k-1}.
  \label{eq:choices}
\end{equation}
To derive this number, we count the zeros of $q$ in $S^\perp$.
The sum of $(-1)^{q(v)}$ over $V$ equals $2^N$, as one finds by summing over $z$ before $x$.
Shifting the summation variable by $w\in V$ and using Eq.~\eqref{eq:quadratic}, we obtain
\begin{equation}
  \sum_{v\in V}(-1)^{q(v)+\beta(v,w)}=(-1)^{q(w)}2^N.
  \label{eq:character}
\end{equation}
If we average this identity over $w\in S$, the left side becomes the sum of $(-1)^{q(v)}$ over $S^\perp$, and the right side remains $2^N$ because $q$ vanishes on $S$.
The number of zeros of $q$ in $S^\perp$ is therefore half of $|S^\perp|+2^N$, and excluding the $2^k$ elements of $S$ gives Eq.~\eqref{eq:choices}.

Since the number of choices depends only on $k$, all ordered bases generated by this procedure are equally likely.
This symmetry also determines the distribution of elements of $L$ other than the basis vectors.
For $a\in\mathbb F_2^r$, we write $v(a)=\sum_ja_jv_j$, so that $v(a_*)=h$ for $a_*=(1,0,\ldots,0)$.
Any fixed list of linearly independent coefficient vectors that starts with $a_*$ can be completed to a basis of $\mathbb F_2^r$.
The corresponding change of the ordered basis of $L$ fixes $h$ and preserves the uniform distribution.
The images of the list under $a\mapsto v(a)$ therefore have the same joint distribution as the first vectors of the sampled basis.
In particular, given the images of the first $k$ vectors of the list, the next image takes any value in $V$ with conditional probability at most
\begin{equation}
  \frac1{A_k}\le2^{k+1}\,2^{-2N}.
  \label{eq:conditional}
\end{equation}

\subsection{Diagonal Pauli operators in the subspace}
\label{app:diagonal}

We show that, with probability tending to one, $0$ and $h$ are the only labels of the form $(0,z)$ in $L$.
These are the labels $v(a)$ with $a\in\Span(a_*)$.
For every other coefficient vector $a$, the label $v(a)$ is uniformly distributed over the $A_1$ possible values of the second basis vector.
Since there are $2^N$ labels of the form $(0,z)$, $v(a)$ has this form with probability at most $2^N/A_1$.
By a union bound over the at most $2^r$ vectors $a$, the probability that this happens for any of them is at most $2^{r+N}/A_1\le2^{r+2-N}$, which tends to zero.

\subsection{Vanishing of the covariance matrix}

To prove the second statement in Lemma~\ref{lem:subspace}, it suffices to show that, with probability tending to one, $L^\perp$ contains no label of a product of two distinct Majorana operators.
Every such product then anticommutes with at least one of the operators $P_{v_j}$ and therefore has zero expectation value in every state in the range of $\Pi$.

We first bound the probability that a fixed label $w\notin\{0,h\}$ belongs to $L^\perp$.
Suppose that $w$ lies in $S^\perp\setminus S$ when $S$ has dimension $k$, and let $v$ be the next vector drawn.
The vector $v$ puts $w$ into the span only if $v\in w+S$, which happens with probability at most $2^k/A_k$.
For $w$ to remain orthogonal to the span, $v$ must satisfy $\beta(v,w)=0$.
This linear condition selects half of $S^\perp$, and averaging Eq.~\eqref{eq:character} over $S+\Span(w)$ shows that the sum of $(-1)^{q(v)}$ over this half has absolute value at most $2^N$.
This half thus contains at most $2^{2N-k-2}+2^{N-1}$ zeros of $q$, so the conditional probability that $w$ remains orthogonal to the span is at most $1/2+2^{k-N}$.

If $w\in L^\perp$, then $w$ is orthogonal to the span at every step, because the span only grows.
In this case, $w$ either enters the span at some step or remains orthogonal to it at every step without entering it.
Adding the probabilities of these two events gives
\begin{equation}
  \begin{aligned}
    \Pr(w\in L^\perp)
     & \le \sum_{k=1}^{r-1}\frac{2^k}{A_k}
    +\prod_{k=1}^{r-1}\left(\frac12+2^{k-N}\right) \\
     & =O(2^{2r-2N}+2^{-r}).
  \end{aligned}
  \label{eq:orthogonality}
\end{equation}
This bound applies to every product of two distinct Majorana operators.
Indeed, the label of such a product is neither $0$ nor $h$, because $P_h$ is, up to a phase, the product of all $2N$ Majorana operators.
Since the bound decreases exponentially with $N$, a union bound over the $\binom{2N}{2}$ products completes the proof.

\section{Uniform bounds on Gaussian overlaps}
\label{app:projector}

In this appendix, we prove Lemma~\ref{lem:projector}, which contains Eq.~\eqref{eq:uniform} as the case $t=1$.
The proof consists of three steps.
First, we bound $\langle g|\Pi^{\otimes t}|g\rangle$ by a sum of absolute values of Pfaffians, each of which is at most the exponential of an affine function of the squared entries of the covariance matrix.
Second, we use the convexity of the exponential to reduce the maximum over Gaussian states to a maximum over permutations.
Third, we average over the random subspace $L$ for each permutation.
We fix $1\le t\le T$ and take a union bound over $t$ at the end.
Throughout this appendix, we write $m=\lfloor t/2\rfloor$, and the constants in $O(\cdot)$ depend only on $T$.

\subsection{Bounds on Pfaffians}

To apply Wick's rule, we express the Pauli operators in terms of Majorana operators.
Up to a phase, each $P_v$ is a monomial in the Majorana operators, and we let the string $u(v)\in\mathbb F_2^{2N}$ indicate which of them appear in it.
The map $v\mapsto u(v)$ is a linear bijection, because the Pauli operators and the Majorana monomials are both operator bases up to phases, and multiplying two operators adds their labels in both cases.
For $v\in L$, the monomial has even degree because $P_v$ commutes with parity.
A product of such operators on different copies is therefore a Majorana monomial without additional parity strings.

We now expand the projectors in $\Pi^{\otimes t}$.
For a tuple $A=(a_1,a_2,\ldots,a_t)$ of vectors in $\mathbb F_2^r$, we concatenate the strings $u(v(a_b))$ for $b=1,2,\ldots,t$ into a string $u\in\mathbb F_2^{2tN}$ and denote by $\Sigma$ the set of positions where $u$ equals one.
For $g\in\mathcal G_{tN}$, let $\Gamma$ be its real covariance matrix with entries $\Gamma_{ik}=-\tfrac i2\langle g|[\gamma_i,\gamma_k]|g\rangle$.
By Wick's rule, we then have
\begin{equation}
  2^{tr}\langle g|\Pi^{\otimes t}|g\rangle\le Z_g:=\sum_Aw_g(A),
  \label{eq:zg}
\end{equation}
where the sum runs over all tuples and the weight $w_g(A)=|\Pf\Gamma_{\Sigma,\Sigma}|$ is at most one.
We will show that, with probability tending to one, $Z_g\le2^{mr}N^{O(1)}$ for all $g$ simultaneously, which implies Eq.~\eqref{eq:projector-bound} because $t-m=\lceil t/2\rceil$.

We bound the weights in terms of the squared entries of $\Gamma$.
Since $g$ is pure, we have $\Gamma\Gamma^{\mathsf T}=I$~\cite{DiasKoenig2024}, so the matrix $\mathcal B$ with entries $\mathcal B_{ik}=\Gamma_{ik}^2$ is doubly stochastic and has zero diagonal.
We define
\begin{equation}
  \Delta_b(\mathcal B,u)=\sum_{i\in\text{copy }b}\ \sum_k\mathcal B_{ik}\mathbf 1_{u_i\ne u_k},\qquad
  \Delta=\sum_{b=1}^t\Delta_b.
  \label{eq:mismatch}
\end{equation}
Here, $\Delta_b$ is the total weight that $\mathcal B$ places on pairs of positions $(i,k)$ with different bits for which $i$ lies in copy $b$, and $\Delta$ is the sum over all copies.
We need two upper bounds on $w_g(A)$ in terms of these quantities, and in Appendix~\ref{app:counting} we choose between them depending on the tuple.

The first bound involves all the copies.
We set $G=\Gamma_{\Sigma,\Sigma^c}$, so that $\Gamma_{\Sigma,\Sigma}\Gamma_{\Sigma,\Sigma}^{\mathsf T}=I-GG^{\mathsf T}$.
Using $\Pf(\cdot)^2=\det(\cdot)$ and applying $1-x\le e^{-x}$ to the eigenvalues of $GG^{\mathsf T}$, we find
\begin{equation}
  w_g(A)=\det(I-GG^{\mathsf T})^{1/4}\le e^{-\Delta(\mathcal B,u)/8}.
  \label{eq:weight-global}
\end{equation}
Here, we used $\Delta=2\|G\|_F^2$, which holds because each squared entry of $G$ enters twice in $\Delta$.

The second bound involves only a single copy $b$.
The Majorana monomials on $\Sigma$ and on its complement $\Sigma^c$ multiply to the parity operator up to a phase, so the corresponding Pfaffians have equal modulus.
By Hadamard's inequality, the determinant of $\Gamma_{\Sigma,\Sigma}$ is at most the product of its row norms, and the same holds for $\Gamma_{\Sigma^c,\Sigma^c}$.
The squared norm of row $i$ in the respective matrix is $1-\sum_k\mathcal B_{ik}\mathbf 1_{u_i\ne u_k}$.
We take the geometric mean of the two resulting bounds on $w_g(A)$ and drop the rows outside copy $b$, whose norms are at most one.
Applying the inequality of arithmetic and geometric means to the rows of copy $b$, we obtain
\begin{equation}
  w_g(A)\le\left(1-\frac{\Delta_b(\mathcal B,u)}{2N}\right)^{N/4}.
  \label{eq:hadamard}
\end{equation}
To turn this bound into an exponential, we use that the concave function $\tfrac14\ln(1-x)$ lies below its tangent of slope $-\lambda$.
For $\lambda=2/5$, this gives
\begin{equation}
  w_g(A)\le e^{\kappa N-\lambda\Delta_b(\mathcal B,u)/2},\qquad
  \kappa=\lambda-\frac14-\frac14\ln(4\lambda).
  \label{eq:weight-block}
\end{equation}
The right sides of Eqs.~\eqref{eq:weight-global} and~\eqref{eq:weight-block} are both exponentials of affine functions of $\mathcal B$.

\subsection{Reduction to permutation matrices}

We now bound a high power of $Z_g$ by a quantity that does not depend on $g$.
The high power will allow us to take a union bound over all permutations in the last step of the proof.
For a tuple $A$ and a subspace $H\subset\mathbb F_2^r$ containing $a_*$, let
\begin{equation}
  d=\dim(H+\Span\{a_1,a_2,\ldots,a_t\})-\dim H
  \label{eq:increment}
\end{equation}
be the number of new independent vectors that $A$ adds to $H$.
Let $\ell=\lceil C\ln(2N)\rceil$, where we choose the constant $C$ below depending on $T$.
We call a sequence $(A_1,A_2,\ldots,A_\ell)$ of tuples admissible if every tuple adds $d>m$ new independent vectors to the span $H$ of $a_*$ and all the preceding tuples.
This span has dimension at most $1+t\ell$, which is less than $r$ for large $N$.

Most of the weight in $Z_g$ lies on tuples that are allowed in admissible sequences.
For a given span $H$, the number of tuples that add $d$ new independent vectors is at most $2^{dr+O(\ell)}$.
Indeed, we can first choose the positions of these $d$ vectors in the tuple, then the vectors themselves freely, and finally the remaining vectors in the enlarged span.
The number of tuples with $d\le m$, which are excluded at a given step, is thus at most some $\mathcal R=2^{mr+O(\ell)}$.
Suppose now that $Z_g>2\mathcal R$.
Since every weight is at most one, the tuples allowed at each step have a total weight of at least $Z_g-\mathcal R\ge Z_g/2$.
Summing $\prod_iw_g(A_i)$ over all admissible sequences, one step at a time, therefore gives at least $(Z_g/2)^\ell$.

We next use the convexity of the exponential.
We replace each weight $w_g(A_i)$ by an upper bound $f_{A_i}(\mathcal B,u_i)$, where $u_i$ is the string of $A_i$ and $f_{A_i}$ is the right side of either Eq.~\eqref{eq:weight-global} or Eq.~\eqref{eq:weight-block}.
The choice between the two depends only on the coefficient vectors in $A_i$ and on the preceding span (see Appendix~\ref{app:counting}).
Each product $\prod_if_{A_i}(\mathcal B,u_i)$ is then the exponential of an affine function of $\mathcal B$ and hence convex in $\mathcal B$.
By the Birkhoff-von Neumann theorem, $\mathcal B$ is a convex combination of permutation matrices $\mathcal P_\pi$, and the permutations $\pi$ are derangements because the diagonal of $\mathcal B$ vanishes.
For $Z_g>2\mathcal R$, we therefore obtain
\begin{equation}
  \left(\frac{Z_g}2\right)^\ell\le\max_\pi Y_\pi,\quad
  Y_\pi=\sum_{\text{admissible}}\prod_{i=1}^\ell f_{A_i}(\mathcal P_\pi,u_i).
  \label{eq:permutation}
\end{equation}
The right side does not depend on $g$, but it depends on the random subspace $L$ through the strings $u_i$.
The same permutation enters all the factors of each product, because all the weights involve the same matrix $\mathcal B$.

\subsection{Counting independent Pauli labels}
\label{app:counting}

We now average the factors in Eq.~\eqref{eq:permutation} over the random labels.
The following lemma shows that the average decreases exponentially with the number of new independent labels.

\begin{lemma}\label{lem:step}
  Let $r\le N/5$, and let $A$ be a tuple that adds $d>m$ new independent vectors to $H$.
  Suppose that the strings $u(v(a))$ are fixed for $a\in H$ and that the strings of $d$ new independent vectors of the tuple are independent and uniformly random in $\mathbb F_2^{2N}$.
  Then $f_A$ can be chosen as the right side of either Eq.~\eqref{eq:weight-global} or Eq.~\eqref{eq:weight-block}, depending only on $A$ and $H$, such that, for every derangement $\pi$ of the $2tN$ positions,
  \begin{equation}
    \mathbb E\,f_A(\mathcal P_\pi,u)\le2^{-(d-m)r-\eta N},\qquad \eta=\frac1{100}.
    \label{eq:step}
  \end{equation}
\end{lemma}

\begin{proof}
  We first express the bits of $u$ in terms of the random strings.
  Modulo $H$, each vector $a_b$ is a linear combination of the $d$ new vectors, and we collect its coefficients in a row $c_b\in\mathbb F_2^d$.
  The rows $c_1,c_2,\ldots,c_t$ have rank $d$.
  The bit at site $k\in\{1,2,\ldots,2N\}$ of copy $b$ is then
  \begin{equation}
    u_{b,k}=c_b\cdot X_k+z_{b,k},
    \label{eq:affine}
  \end{equation}
  where $X_k\in\mathbb F_2^d$ contains the $k$th bits of the $d$ random strings and the offsets $z_{b,k}$ are fixed.
  The vectors $X_k$ are independent and uniformly random.

  For a permutation matrix $\mathcal P_\pi$, the quantities $\Delta$ and $\Delta_b$ count edges of a graph.
  We draw a directed edge $i\to\pi(i)$ from each position $i$ and assign to it the bit $u_i+u_{\pi(i)}$.
  Then $\Delta$ is the number of edges whose bit equals one, and $\Delta_b$ is the number of such edges that start in copy $b$.
  It remains to find sufficiently many edges whose bits are independent, for which we distinguish two cases.

  \textit{Case 1: $t$ is even or $d\ge m+2$.}
  We use the bound in Eq.~\eqref{eq:weight-global}.
  The number of odd cycles of $\pi$ is even, because the total number of positions is even.
  Alternating along each cycle and balancing the extra edges of the odd cycles, we can therefore divide the $2tN$ edges into two sets of $tN$ edges such that neither set contains an entire cycle.
  Each set then forms a forest, so the bits of its edges would be linearly independent functions of $u$ if $u$ were unrestricted.
  By Eq.~\eqref{eq:affine}, the strings $u$ lie in an affine space of codimension $2N(t-d)$, which lowers the rank by at most this amount.
  Each set therefore contains at least $tN-2N(t-d)=(2d-t)N$ edges whose bits are independent and uniformly random.
  We discard the other edges, whose factors are at most one, and apply the Cauchy-Schwarz inequality to the product of the contributions of the two sets to obtain
  \begin{equation}
    \mathbb E\,e^{-\Delta/8}\le\left(\frac{1+e^{-1/4}}2\right)^{(2d-t)N}\le2^{-0.169(2d-t)N}.
    \label{eq:case-global}
  \end{equation}
  In this case, we have $2d-t\ge\tfrac32(d-m)$, so $0.169(2d-t)N$ exceeds $(d-m)N/5+N/100$.
  Since $r\le N/5$, this proves Eq.~\eqref{eq:step}.

  \textit{Case 2: $t=2m+1$ and $d=m+1$.}
  We use the bound in Eq.~\eqref{eq:weight-block} for a suitable copy $b$.
  Since the rows $c_1,c_2,\ldots,c_t$ have rank $d$, they include at least $d$ distinct nonzero vectors.
  There are only $t=2d-1$ rows, so at least one nonzero row occurs exactly once, and we let $b$ be the first copy with such a row.

  The bits of the edges starting in copy $b$ are linearly dependent only through cycles inside copy $b$.
  To see this, consider a nonempty set of edges starting in copy $b$ for which the linear parts of the bits sum to zero, and let $\mathcal K$ be the set of their starting sites.
  Each $k\in\mathcal K$ contributes $c_b\ne0$ to the coefficient of $X_k$, so at least one of the edges must end at site $k$ of some copy.
  Since there are as many edges as sites in $\mathcal K$, exactly one edge ends at each of these sites, and the row of the copy in which it ends must equal $c_b$.
  The row $c_b$ occurs only once, so all these edges end in copy $b$.
  The edges therefore form a union of cycles of $\pi$ that lie entirely inside copy $b$.

  We now split the $2N$ edges starting in copy $b$ into two sets of size $N$ such that each set contains at least one edge of every such cycle.
  This is possible because $\pi$ is a derangement and therefore has at most $N$ cycles inside the copy.
  Neither set then contains an entire cycle, so the bits within each set are independent and uniformly random.
  As in Case 1, the Cauchy-Schwarz inequality gives
  \begin{equation}
    \mathbb E\,f_A(\mathcal P_\pi,u)\le e^{\kappa N}\left(\frac{1+e^{-\lambda}}2\right)^N\le2^{-0.212N}.
    \label{eq:case-block}
  \end{equation}
  Since $d-m=1$ and $r\le N/5$, this proves Eq.~\eqref{eq:step}.
\end{proof}

\subsection{A uniform bound for tensor powers}

We now bound $Y_\pi$ for a random $L$ and complete the proof of Lemma~\ref{lem:projector}.
For a fixed admissible sequence, we reveal the images of its new independent vectors step by step.
By Eq.~\eqref{eq:conditional}, replacing their conditional distribution by that of independent and uniformly random strings costs a factor of at most $2^{O(\ell)}$ per step.
After this replacement, Lemma~\ref{lem:step} applies at each step, because it holds for all values of the previously revealed labels.
Multiplying its bound by the number $2^{dr+O(\ell)}$ of tuples and summing over $d$, we obtain a factor of at most $2^{mr-\eta N+O(\ell)}$ per step, so
\begin{equation}
  \mathbb E\,Y_\pi\le2^{mr\ell-\eta N\ell+O(\ell^2)}.
  \label{eq:moment-average}
\end{equation}
By Markov's inequality and a union bound over the at most $(2tN)!$ derangements, the probability that $Y_\pi$ exceeds $2^{mr\ell}$ for some $\pi$ is at most
\begin{equation}
  (2tN)!\;2^{-\eta N\ell+O(\ell^2)}.
  \label{eq:union}
\end{equation}
Since $\ln(2tN)!=O(N\ln N)$ and $\ell\ge C\ln(2N)$, this probability tends to zero if $C$ is large enough.

If no $Y_\pi$ exceeds $2^{mr\ell}$, Eq.~\eqref{eq:permutation} shows that every $g\in\mathcal G_{tN}$ satisfies $Z_g\le\max\{2\mathcal R,2^{mr+1}\}=2^{mr}N^{O(1)}$.
By Eq.~\eqref{eq:zg}, this proves Eq.~\eqref{eq:projector-bound} for the given $t$, and a union bound over $1\le t\le T$ completes the proof of Lemma~\ref{lem:projector}.

\section{Concentration of random superpositions}
\label{app:concentration}

In this appendix, we prove Lemma~\ref{lem:overlap}.
We first construct a finite net for the set of Gaussian states, then bound the overlap with each state in the net by a moment inequality, and finally extend the bound to all Gaussian states.

\subsection{A finite net for Gaussian states}

A net of radius $\eta$ for $\mathcal G_n$ is a finite subset of $\mathcal G_n$ such that every state in $\mathcal G_n$ is within distance $\eta$, in vector norm, of some state in the subset.
For $0<\eta<1/2$, there is such a net for which the logarithm of the number of states is $O(n^2\log(n/\eta))$.
To construct it, we use the fact that every pure Gaussian state of a given parity is obtained from a fixed occupation vector by a Gaussian unitary and an overall phase.
The unitary acts on the Majorana operators by a special orthogonal matrix, which is a product of $O(n^2)$ plane rotations in a fixed order.
Each rotation corresponds to a Gaussian unitary that is Lipschitz continuous in the rotation angle with respect to the operator norm, with a constant independent of $n$.
If we round the angles and the overall phase to a grid with spacing of order $\eta/n^2$, the errors add up to at most $\eta$.
The states obtained from the grid points therefore form the desired net.

\subsection{Moment bounds for random signs}

For a fixed $g\in\mathcal G_{tN}$, we bound the moments of $\langle g|W_j\rangle$ over the signs.
We begin with the second moment.
The product of the signs for an index tuple depends only on the set of indices that occur an odd number of times, and the products for distinct sets are orthonormal.
As shown in Sec.~\ref{sec:overlaps}, at most $t!\,D^j$ tuples in $W_j$ share the same set.
Applying the Cauchy-Schwarz inequality to these tuples, we obtain
\begin{equation}
  \mathbb E|\langle g|W_j\rangle|^2
  \le t!\,D^{j-t}\langle g|\Pi^{\otimes t}|g\rangle
  \le\sigma_j^2,
  \label{eq:second-moment}
\end{equation}
where $\sigma_j^2=N^{O_T(1)}D^j/K_t$ and the last step uses Eq.~\eqref{eq:projector-bound} and $D^{-t}2^{-\lceil t/2\rceil r}=K_t^{-1}$.

Higher moments show that much larger overlaps are very unlikely.
The real and imaginary parts of $\langle g|W_j\rangle$ are polynomials of degree at most $t$ in independent signs, so by the Bonami-Beckner inequality their $L^{2p}$ norms are at most $(2p-1)^{t/2}\sigma_j$~\cite{ODonnell2014}.
Setting $p=N^4$ and applying Markov's inequality to the $2p$th moment, we find that each part exceeds $e(2p-1)^{t/2}\sigma_j$ in modulus with probability at most $e^{-2p}$.
Since $(2p-1)^{t/2}=N^{O_T(1)}$, the overlap is thus at most $N^{O_T(1)}\sigma_j$ except with probability at most $2e^{-2N^4}$.

\subsection{Uniform estimates for tensor powers}

We now extend this estimate to all Gaussian states.
For $n=tN$ and $\eta=2^{-tN}$, the net contains $\exp(O_T(N^3))$ states, which is much smaller than $e^{2N^4}$.
By a union bound over the states in the net, $1\le t\le T$, and $0\le j\le\lfloor t/2\rfloor$, all the corresponding overlaps are at most $N^{O_T(1)}\sigma_j$ with probability tending to one.
Every Gaussian state is within distance $\eta$ of a state in the net, and $\|W_j\|\le1$, so its overlap with $W_j$ differs from that of the nearby state by at most $\eta\le K_t^{-1/2}$.
This proves Lemma~\ref{lem:overlap}.

\end{document}